\documentclass[11pt,a4paper]{article}

\usepackage{amsmath,amssymb,amsthm,booktabs,xcolor}
\DeclareFontFamily{OMX}{cmex}{}
\DeclareFontShape{OMX}{cmex}{m}{n}{<->cmex10}{}
\usepackage[margin=25.8mm,headheight=15pt]{geometry}
\usepackage[colorlinks=true,allcolors=teal]{hyperref}
\definecolor{ink}{HTML}{133D54}
\newtheorem{thm}{Theorem}[section]
\newtheorem{lem}[thm]{Lemma}

\newtheorem{cor}[thm]{Corollary}
\theoremstyle{remark}

\theoremstyle{plain}
\newtheorem{theorem}[thm]{Theorem}

\newtheorem{corollary}[thm]{Corollary}
\title{Coefficient Descent and the Effect of Completion on Reduced-Norm and Relative-Boundary Kernels}
\author{Requirebuzz}
\date{}
\begin{document}
\maketitle\thispagestyle{plain}
\begin{abstract}
We compare the division algebra with finite acting support to the
classical quotient of a completed Iwasawa algebra. Over $\mathbf Z_p$
we compute the former reduced Whitehead group and realize every split
projection of finite abelian $p$-groups onto the simultaneous kernel
of reduced norm and relative boundary. In the other direction the
source can be trivial while the target has arbitrarily large order.
We give a coefficient descent formula for arbitrary faithful lattices
when adjoining the roots of unity of the action exponent has degree
prime to $p$. It applies to every coefficient field for elementary
abelian actions. The extra term takes Galois invariants after quotienting
roots of unity. A dyadic example has an explicit representative involving
a quadratic power series.
\end{abstract}
\paragraph{Reading the comparison.}
The two division algebras in this paper differ in how the acting directions
are treated. On both sides we complete the lattice variables.
On the finite-support side we then use the division subring generated
by the lattice fractions and the acting group. On the other side we
complete the entire group algebra before taking classical fractions.
For the latter algebra $D_K$ and its order $\Lambda_K$ our target is
\[
 J_K(G)=\ker(\operatorname{Nrd},\partial)
       =\mathrm{SK}_1(D_K)\cap\operatorname{im}\big(K_1(\Lambda_K)
             \longrightarrow K_1(D_K)\big)
\]
by relative exactness. The integral Artin kernel $\mathcal D(G)$ of
Section~\ref{sec:latticeunits} lives on the order. Only its image
can contribute to the displayed group.

The coefficient formula is Theorem~\ref{ramplus:main}. The simpler
formula of Theorem~\ref{ram:main} provides the filtration argument and
also covers small ramification without adjoining all character values.
For the appearance of new classes see Corollaries~\ref{ramplus:example}
and~\ref{biggain}. For loss of classes over the original coefficients
see Theorems~\ref{thm:latticeunits} and~\ref{thm:ratfull} and
Corollary~\ref{cor:projection}. Sections~\ref{sec:latticeunits}
and~\ref{sec:ratfull} can be read independently of the coefficient
calculation.

\section{Descent through a ramified coefficient ring}\label{sec:ram}
We use the notation and numbered inputs of the private draft c3ed.
In particular
\[
 G=L\rtimes T,\quad T_0=\ker(T\twoheadrightarrow V),\quad
 A=L\times T_0,\quad n=|V|,\quad e=\exp V=p^a.
\]
Here $L$ and $T$ are finite free $\mathbf Z_p$-modules, $V$ is a noncyclic
finite abelian $p$-group, and $L$ is a faithful $V$-lattice. Write
$D_K$ for the classical quotient of $\Lambda_K=\mathcal O_K[[G]]$,
and $J_K$ for the image of integral $K_1$ in $K_1(D_K)$ intersected
with the kernel of reduced norm. Let $K/\mathbf Q_p$ be finite with maximal unramified subfield
$K_0$. Put $E=v_K(p)$ for the absolute ramification index of $K$,
with $v_K$ normalized on $K$,
and $b=1+v_p(E)$. Assume one of the following conditions.
\begin{align}
 & E<p-1, \tag{R1}\label{ram:small}\\
 & b\ge a,\qquad [K(\mu_{p^b}):K]\text{ is prime to }p.
 \tag{R2}\label{ram:large}
\end{align}
In particular \eqref{ram:large} applies to all finite tamely ramified
extensions of $\mathbf Q_p(\mu_{p^s})$ for $s\ge a$ with arbitrary
residue degree. The depth $s$ is unbounded.

\begin{thm}[Coefficient descent]\label{ram:main}
Under \eqref{ram:small} or \eqref{ram:large}, the maps of coefficient
extension and scalar inclusion give the internal direct sum
\[
 J_K=\operatorname{im}(J_{K_0}\longrightarrow J_K)
 \ \oplus\ \mu_n(K)/\mu_e(K).
\]
Here $\mu_m(K)=\{c\in K:c^m=1\}$. We do not assume injectivity
on $J_{K_0}$. In particular $J_K$ is finite by c3ed, Theorem~8.1.
\end{thm}

\begin{cor}\label{ram:exact}
If also $L=P\oplus\bigoplus_i\operatorname{Inf}_{Q_i}^V
(\mathbf Z_p[Q_i]/\mathbf Z_p N_{Q_i})$, where $P$ is permutation,
$Q_i$ are quotients of $V$ of exponent $e$, and
$N_{Q_i}=\sum_{q\in Q_i}q$, then
\[
 J_K\simeq
 \left(\bigoplus_i\mathbf Z/(|Q_i|/e)\right)
 \oplus \mu_n(K)/\mu_e(K).
\]
The first generators are the images of the identity basis elements
and the last summand consists of scalar classes.
\end{cor}
\begin{proof}
Apply Theorem~\ref{ram:main} and the persistence and exhaustion
assertions of c3ed, Theorem~1.1. Only unramified exhaustion is used.
\end{proof}

\paragraph{Inputs and conventions.}
The crossed product and lattice determinant are as in c3ed, Section~2.
In particular the quotient is a division algebra split by the lattice
field $M=\operatorname{Frac}\mathcal O_K[[A]]$, and the determinant
in the lattice basis is its reduced norm. A character $\chi$ of
$W\le V$ with values in $K$ induces an inner twist on the subalgebra
for $G_W=L\rtimes T_W$, with $T_W$ the inverse image of $W$ in $T$.
Indeed independence of the distinct automorphisms of $M$ gives a
nonzero $f\in M$ with $w(f)/f=\chi(w)$ by a character projector.
Conjugating by $f^{-1}$ multiplies a term over $w$ by $\chi(w)$.
A cocycle $z:W\to L$ likewise gives an inner twist
$\theta_z(x,t)=(x+z(\bar t),t)$ by the field cocycle argument of
c3ed, Lemma~4.4. Consequently ratios by these twists vanish in
generic $K_1$, also after inclusion from $G_W$.

Let $k$ be the residue field and $\pi$ a uniformizer of $K$.
Put $\mathcal M_R=R[[\mathcal C(G)]]$ for measures on conjugacy classes,
and write $q$ for class projection. A subscript $j$ means classes
whose image in $V$ has order $p^j$. Write $P$ on $\mathcal M_k$
for pushforward by the $p$-power map with coefficient Frobenius.
On the component $0$ this map is injective, since raising to $p$
on the orbit space $A/V$ is injective by torsion-freeness.
Locally constant test functions on a closed image extend to the
ambient profinite space.

Use the ordinary class logarithm $\ell$ at finite group levels as
in c3ed, Lemma~4.1. For general $K$, its additivity follows by taking
traces in split representations, first raising to a power sufficiently
close to one, and using that characters span class functions in
characteristic zero. The component $\ell_0$ vanishes on a unit of
reduced norm one by the lattice trace argument of c3ed, Section~4.
For $y\in 1+\pi\Lambda_K$ the ordinary logarithm is bounded and
converges uniformly in the coefficient topology, so
$\ell(y)\in\mathcal M_{\mathcal O_K}[1/p]$.
We use the integral logarithm only over $K_0$. For an unramified
unit $u_0\in\Lambda_{K_0}^\times$, c3ed, Lemma~4.1 gives
$\mathcal L(u_0)=(1-\Phi/p)\ell(u_0)$ integral, where
$\Phi$ uses unramified Frobenius and $p$-power pushforward.
The same lemma applies to $G_W$ for every $W$, since its logarithm
statement uses only finite $p$-groups and unramified coefficients.
In particular every unramified class measure with zero mass and
zero first moment is $\mathcal L(f)$ for some augmentation-one
unit $f$. For a point mass $c\langle g\rangle$ the moment is
$\operatorname{Tr}_{K_0/\mathbf Q_p}(c)\bar g$ in the appropriate
abelianization.

\subsection{Which leading terms can occur?}
For $h\ge1$ let $B_h$ be the closed subset of $A/V$ given by
$p^h$-th powers of classes of index $h$. Put $B_h=\varnothing$
if $h>a$. The image in $T_0$ of such a power is $p^h t$ with
$\bar t$ of order exactly $p^h$.

\begin{lem}\label{ram:denom}
For an integral unramified measure $c$ put
$R(c)=\sum_{i=0}^a p^{-i}\Phi^i c_i$.
If $R(c)$ has denominator exactly $p^h$, with $h>0$, then
$p^hR(c)\bmod p$ is supported on $B_h$.
\end{lem}
\begin{proof}
For a highest remaining $i>h$ we have $\Phi^i c_i=0$ modulo $p$.
The kernel of this pushforward modulo $p$ is the closed span of
differences on its fibres. Indeed continuous linear forms on the
measure space are locally constant test functions, and the ones
annihilating the differences factor through the compact image.
They separate the quotient by the closed span. Lift a measure
in this kernel to an integral measure $D_i$ with $\Phi^iD_i=0$
by compactness, using finite sums of lifts of point differences.
Thus $c_i=D_i+pC_i$. Removing $D_i$ and $(p-\Phi)C_i$ preserves
$R$ and cancels the highest component. Iteration proves the claim.
\end{proof}

Suppose
\[
 \ell_0(u_0)+\ell_0(y)=0,\qquad y\in1+\pi^r\Lambda_K,\quad 1\le r<E,
 \qquad X=q((y-1)/\pi^r)\bmod\pi.
\]
Then $\ell_0(u_0)$ is bounded. By telescoping at each finite level
we have
\begin{equation}\label{ram:balance}
 R(\mathcal L(u_0))=(1-\Phi/p)\ell_0(u_0)
 =-(1-\Phi/p)\ell_0(y).
\end{equation}
Here $\ell_0(y)$ is already unramified by the assumed equality. All its finite-level coordinates lie in $K_0$ with a uniform lower
bound on their valuations. No Frobenius on $K$ is required.
Define
\[
 d=\min_{m\ge0}(p^m r-mE),\qquad
 I=\{m:p^m r-mE=d\}.
\]
The differences of successive terms increase strictly. Thus $I$
has one member or consists of $j-1,j$ with
$r=E/\varphi(p^j)$, where $\varphi$ is Euler's totient.

\begin{lem}\label{ram:leading}
The valuation of $\ell_0(y)$ is strictly greater than $d$.
For $I=\{m\}$ this implies $P^m X_{\le m}=0$. For a tie, if
$\mu_{p^j}\subset K$, rescale by using
$X=q((y-1)/\delta)\bmod\pi$ with $\delta=\zeta_{p^j}-1$ and
$\zeta_{p^j}$ primitive. Then
\begin{equation}\label{ram:tie}
 P^{j-1}X_{\le j-1}=P^j X_{\le j}.
\end{equation}
\end{lem}
\begin{proof}
In the series for $\log y$ only exponents $p^m$ with $m\in I$
can contribute at valuation $d$, since the term of exponent $s$
has valuation at least $sr-Ev_p(s)$. Modulo $\pi$ the class of
a $p$-th power is the coefficient Frobenius followed by power
pushforward of the class, by grouping words into cyclic orbits at
finite levels. Thus the putative leading measure on $A/V$ is a
sum of nonzero scalar multiples of $P^mX_{\le m}$ for $m\in I$.

If this measure is nonzero, $d/E$ is integral since $\ell_0(y)$ is
unramified. Take $m=\min I$. We have $m>0$ since $0<r<E$.
Comparison with $m-1$ gives
$0<p^m r/E<p/(p-1)$, so $p^m r/E=1$ and $d/E=1-m$.
The right side of \eqref{ram:balance} then has denominator exactly
$p^m$ by injectivity of $P$ on $A/V$.
After scaling, its residue has $T$-coordinates of the form
$p^{i+1}t$ with $i\in I$ and $p^i\bar t=0$. None is $p^m t'$
with $\bar t'$ of order $p^m$, since equality would force
$t'=p^{i+1-m}t$ by torsion-freeness, hence
$p^{m-1}\bar t'=0$. This contradicts Lemma~\ref{ram:denom}.
The asserted vanishing follows. At a tie the ratio of the two
coefficients, using $\delta$ in place of $\pi^r$, reduces to $-1$.
Indeed $\delta^{\varphi(p^j)}/p\equiv-1\bmod\pi$ by the cyclotomic
polynomial at $1+\delta$, and the possible sign change at two
is immaterial in the residue field.
\end{proof}

\subsection{Lifting the residue correction}
For $\tau\in K$ of valuation $r>0$ write
$q_\tau(f)=q((f-1)/\tau)\bmod\pi$ on $1+\pi^r\Lambda_K$.
This is an additive homomorphism on the multiplicative group.
We use two elementary facts.

First, if $q_\tau(f)=0$, multiplication by finitely many integral
commutators brings $f$ into $1+\pi^{r+1}\Lambda_K$.
Indeed the kernel of class projection on $k[[G]]$ equals
$\sum_s(\operatorname{Ad}(s)-1)k[[G]]$ for a finite topological
generating set. This sum is compact and the identity holds on
all finite quotients by telescoping conjugations. Use the
commutators of $s$ and $1+\tau Y$ for lifts $Y$ of the inputs.

Second, every measure $X=X_{\le m}$ with $P^mX=0$ is
$q_\tau(f)$ for a product of finitely many generically trivial
twist ratios in $1+\pi^r\Lambda_K$. For two classes with equal
terminal power up to conjugacy, first conjugate one to make the
powers equal. Their $T$-coordinates agree by torsion-freeness.
At their common image $v$ in $V$ the lattice difference has
zero norm for $C=\langle v\rangle$, since the lattice is
torsion-free. It therefore comes from a cocycle of $C$.
There are only finitely many cocycles needed modulo coboundaries since
$H^1(C,L)$ is finitely generated and killed by $|C|$.
Coboundaries act by conjugation. Lift the pair to $G_C$ to see
that their point difference is a pushed twist difference.
Conversely each such difference above $v$ lies in the kernel.
The finite sum of these pushed difference images is compact,
so the test-function argument of Lemma~\ref{ram:denom} gives
the entire kernel. Lift the input measures to group rings of
the corresponding $G_C$ by compactness and use
$\theta_z(1+\tau Y)/(1+\tau Y)$, with the inverse on the right.
This construction uses no closure of the generic commutator group.

\begin{lem}[Character derivative]\label{ram:derivative}
Suppose $j\ge1$, $\delta=\zeta_{p^j}-1\in K$ with the root
primitive, and $W=V[p^j]$. Every $k$-measure $X_j$ of index $j$
with $\operatorname{Tr}_{k/\mathbf F_p}\varepsilon X_j=0$ is
the index $j$ part of $q_\delta(f)$ for a generically trivial
unit $f$ supported on $G_W$ in $1+\delta\Lambda_K$.
Here $\varepsilon$ is total mass.
\end{lem}
\begin{proof}
The claim is empty if $j>a$. Split $X_j$ into finitely many
pieces of trace-zero mass, each supported on one or two images
$v\in W$ of order $p^j$. Indeed remove each component's mass
at a point, then transfer the point masses to one fixed point
using pairwise differences. For one piece $Z$ choose a linear
form $\lambda:W/W[p^{j-1}]\to\mathbf F_p$ nonzero on its one
or two images. Two proper hyperplanes cannot cover the dual.
By decomposing $W$ into cyclic factors, lift $\lambda$ to
the reduction of the exponent of a character
$\chi:W\to\langle\zeta_{p^j}\rangle$.
Lift $Z/\lambda$ to an unramified class measure $c$ on $G_W$
on the same images, using the surjection of class spaces onto
the relevant classes of $G$. The first moment $\omega(c)$
has $\lambda\omega(c)=0$ because reduction of the unramified
trace is residue trace. Subtract a point mass with trace-one
coefficient above an element representing $\omega(c)$, and
then correct the total mass at the identity. These corrections
lie over $\lambda=0$. Now $c=\mathcal L(h)$ for an unramified
augmentation-one unit $h$ of $G_W$.

Let $\theta_\chi$ multiply terms over $v$ by $\chi(v)$.
For $f=\theta_\chi(h)h^{-1}$ the residue at $\delta$ before
class projection is $(\partial_\lambda h)h^{-1}$, where
$\partial_\lambda(g)=\lambda(\bar g)g$ modulo $\pi$.
We claim that on index $j$ its class projection equals
$\lambda\ell(h)_j=\lambda c_j$ modulo $\pi$. The last equality
holds because no $p$-th power lands at this index in $W$.
To prove the first equality, work at a finite group level
preserving $W$ and write $h=1-U$. In $q(U^s)/s$, group words
of length $s$ into orbits under cyclic rotation. An orbit of
length $d$ consists of a block repeated $m=s/d$ times, up
to rotation. If the product has index $j$ then $p\nmid m$.
Writing $c'$ for the product of the coefficients of a word, the
orbit contributes $c'/m$ to the given class. In
$q((\partial_\lambda U)U^{s-1})$ it contributes $c'$ times
the sum of $\lambda$ on the block, which is
$c'\lambda(\bar g)/m$ modulo $\pi$ for the full product $g$.
Both series with the common minus sign converge at finite level
by nilpotence of the augmentation ideal modulo $p$.
This proves the claim on taking inverse limits. Push to $G$
and multiply the finitely many ratios to obtain the lemma.
\end{proof}

\begin{lem}[One filtration step]\label{ram:step}
Suppose $\ell_0(u_0)+\ell_0(y)=0$ as above, with $1\le r<E$.
Assume $b\ge a$ and
$\mu_{p^b}\subset K$. Then $y$ can be written in generic $K_1$
as a scalar $p$-power root times a unit $y'\in1+\pi^{r+1}\Lambda_K$
with $\ell_0(y')=\ell_0(y)$.
\end{lem}
\begin{proof}
For $l\le a$ with $r>E/\varphi(p^l)$ and $l>0$, each component
over $v$ of order $p^l$ can be removed separately when the
corresponding root is in $K$. For its group-ring lift $Y$,
take the ratio under a character of $\langle v\rangle$
sending $v$ to $\zeta_{p^l}$ of the unit
\[
 1+\frac{\tau}{\zeta_{p^l}-1}Y.
\]
The ratio is in $1+\pi^r\Lambda_K$ and has prescribed leading
class $q(Y)\bmod\pi$ at $\tau$. The coefficient of $Y$ in the
displayed unit has positive valuation. More explicitly, the ratio is
$1+\tau Y(1+\tau Y/(\zeta_{p^l}-1))^{-1}$, since the lift $Y$
is supported over $v$.

For a unique minimum $m$ take $\tau=\pi^r$ and apply this
construction on all indices $l>m$, since $r>E/\varphi(p^{m+1})$.
The remaining lower measure is killed by $P^m$ by
Lemma~\ref{ram:leading}. Use the second elementary fact above.

At a tie $r=E/\varphi(p^j)$ one has $j\le b$ and
$\tau=\delta=\zeta_{p^j}-1$ is available. First remove all
$l>j$. Taking trace of the masses in \eqref{ram:tie} gives
$\operatorname{Tr}_{k/\mathbf F_p}\varepsilon X_j=0$.
Apply Lemma~\ref{ram:derivative} and remove the resulting
unit. All ratios used have reduced norm one, so the balance
condition and \eqref{ram:tie} still hold for the new $X$.
Now $X=X_{\le j-1}$ and $P^{j-1}X$ is fixed by $P$.
Every fixed measure on $A/V$ is a multiple over $\mathbf F_p$
of the identity mass, since iterated $p$-powers shrink uniformly
to the identity. Remove that multiple with an integral power
of the scalar $\zeta_{p^j}$, whose logarithm is zero.
The remaining $X$ is killed by $P^{j-1}$, so the second
elementary fact applies. In both cases the first elementary
fact raises the filtration by one, finishing the proof.
\end{proof}

\subsection{The last layer and the scalar factor}
\begin{lem}\label{ram:deep}
If $s>E/(p-1)$ is an integer, $y\in1+\pi^s\Lambda_K$ and
$\ell_0(y)=0$, its generic
class is trivial.
\end{lem}
\begin{proof}
Lift each component of $\ell(y)$ over $v\ne0$ to a homogeneous
$Y_v\in\pi^s\Lambda_K$. The exponentials $\exp Y_v$ are
generically trivial. Indeed after adjoining $\zeta_p$, a character
of $\langle v\rangle$ taking $v$ to $\zeta_p$ acts by conjugation
and sends $Y_v$ to $\zeta_p Y_v$. The conjugates of $\exp Y_v$
commute and have product one by absolute convergence. They and
$Y_v$ generate a commutative field over the centre, with this
action of order $p$ if $Y_v\ne0$. The cyclic norm-one calculation
in c3ed, Section~2, makes $\exp Y_v$ a commutator there in the
ambient division algebra. To descend, note that its reduced norm
is one already over $K$. Splitting over $M$ and transferring back
kills its class by $n$. Restriction of scalars from $K(\zeta_p)$
also kills it by the extension degree, which divides $p-1$.
Thus its class is zero.

After removal the remaining unit has $\ell=0$. It is a finite
product of commutators already in $\Lambda_K^\times$.
Fix a finite topological generating set $s_1,\ldots,s_d$ of $G$.
Approximate the unit by
$\prod_i[s_i,f_i]$ with $f_i\in1+\pi^s\Lambda_K$, starting
with $f_i=1$. At precision $r\ge s$ the error has logarithm
of class zero, so the class projection of its leading coefficient
vanishes, since here the linear term of the logarithm dominates.
Replace $f_i$ by $f_i(1+\pi^r Y_i)$. The resulting change in
the product at order $r$ is exactly
$\sum_i(\operatorname{Ad}(s_i)-1)Y_i$ modulo $\pi$, since all
$f_i$ reduce to one. The first elementary fact gives the required
inputs. Taking the coefficient-adic limits of the fixed list
of $f_i$ proves the factorization.
\end{proof}

\begin{lem}\label{ram:sign}
A unit $f\in\mathcal O_{K_0}[[T]]^\times$ whose determinant over
$\mathcal O_{K_0}[[T_0]]$ is a scalar $p$-power root has determinant one.
\end{lem}
\begin{proof}
The trace calculation gives $\ell_0(f)=0$. On $T$ every power
map is injective, so the descending argument of
Lemma~\ref{ram:denom} with $R(\mathcal L(f))=0$ gives
$\mathcal L(f)=(p-\Phi)B$ with $B$ supported outside $T_0$.
Taking masses gives $p\varepsilon B=\log\varepsilon f$, since
$p-F$ is invertible on unramified integers for coefficient
Frobenius $F$. The exponential construction of c3ed, Lemma~4.3,
now gives a unit $w$ having this integral logarithm and determinant
one. We justify the determinant assertion on the abelian group $T$
without a faithful action. After extending coefficients, the
determinant is the product over twists by all characters of $V$,
by the character decomposition of the lattice basis. At odd $p$
the factors for each homogeneous exponential multiply to one
by character orthogonality. At two use exactly the connected
sign graph and mass decomposition of that lemma, valid for
noncyclic $V$. For each piece, extend its sign character on the
subgroup generated by the support to a character of $V$ over
algebraic coefficients. Twisting by this character pairs each
value with its inverse by the product identity in that lemma.
More precisely its permutation cycles have even length and
consecutive values are inverse, so the product is one.
Now $f/w$ is a scalar root times an element of $T$ by c3ed,
Lemma~4.1, since the abelian integral Artin kernel vanishes by
finite character separation. The monomial must be trivial by
torsion-freeness and scalarity of its determinant. The remaining
scalar has $n$-th power a $p$-power root, so it has $p$-power
order. Over $K_0$ it is trivial except possibly $-1$ at two,
whose $n$-th power is one.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{ram:main}]
First assume \eqref{ram:small}, or $b\ge a$ and $\mu_{p^b}\subset K$.
An element of $J_K$ is represented by an integral unit $u$ of
reduced norm one, by locality and elementary reduction. Lift the
residue of $u$ modulo $\pi$ to an unramified unit $u_0$ and put
$y=u_0^{-1}u$. We have $\ell_0(u_0)+\ell_0(y)=0$.
Under \eqref{ram:small}, set $s=1$ and $c=1$ and retain this
decomposition. In the other case apply Lemma~\ref{ram:step}
at $r=1,\ldots,E-1$, retaining the scalar roots separately.
In generic $K_1$ there remains
$c\,u_0 y$, with $c$ a scalar $p$-power root,
$y\in1+\pi^E\Lambda_K$, and the same logarithm balance.
As $\pi^E\mathcal O_K=p\mathcal O_K$ and $K_0$ has the same
residue field, an unramified unit in $1+p\Lambda_{K_0}$ matches
$y$ modulo $\pi^{E+1}$. Absorb it into $u_0$ and divide $y$
on the left by it. Set $s=E+1$ in this case.

In both cases $y\in1+\pi^s\Lambda_K$ with $s>E/(p-1)$.
Now $\ell_0(u_0)=-\ell_0(y)$ belongs to
$p^{\lceil s/E\rceil}\mathcal M_{\mathcal O_{K_0}}$ by integrality of
the unramified valuations. Lift it to
$Z\in p^{\lceil s/E\rceil}\mathcal O_{K_0}[[A]]$.
Replace $u_0$ by $u_0\exp(-Z)$ and $y$ by $\exp(Z)y$.
Both index-zero logarithms vanish separately. Lemma~\ref{ram:deep}
kills $y$ generically, so $\operatorname{Nrd}(u_0)=c^{-n}$.
Specializing $L$ to the identity in the lattice basis gives
the determinant in Lemma~\ref{ram:sign}. Thus $c^n=1$ and
$u_0$ represents an element of $J_{K_0}$.

For general \eqref{ram:large} put $K'=K(\mu_{p^b})$. The integer
$b$ is unchanged, since $[K':K]$ is prime to $p$. Apply the
preceding result there and transfer to $K$. Transfer sends a
scalar to its field norm. An element extended from the maximal
unramified subfield $K'_0$ transfers to the extension of its
transfer to $K_0$, multiplied by $[K':KK'_0]$.
Indeed $K$ and $K'_0$ are linearly disjoint over $K_0$ by
total ramification and unramifiedness, and the matrix formula
uses a coefficient basis first over $KK'_0$, then over $K$.
These formulas hold after lattice localization as all new
denominators divide coefficient norms. Transfer preserves
integrality and reduced norm one, the latter by the same
matrix formula after splitting. Extension followed by transfer
multiplies the original class by $[K':K]$, invertible on $J_K$
since splitting and transfer kill $J_K$ by $n$.
This proves generation in both cases.

Finally every scalar in $\mu_e(K)$ is a commutator by the
eigenvector calculation for a cyclic subgroup of order $e$.
Conversely let $c\in\mu_n(K)$ have generic class equal to that
of an unramified integral unit $w$. Extend coefficients to
contain $\mu_e$. The untwisted initial-coefficient argument
of c3ed, Lemma~2.1 and Corollary~5.3, applied to $c/w$, gives
\[
 c\equiv\varepsilon(w)\pmod{(\zeta_e-1)\mathcal O'}
\]
over the enlarged integers. Indeed the initial coefficient of
$w$ is its specialization at $L=1$, a unit of the $T$-ring,
and the initial coefficient of a commutator is one modulo
$\zeta_e-1$ at the uniformizer prime. The congruence contracts
to the integral series ring and survives augmentation of $T$.
As $\varepsilon(w)$ is unramified and reduces to one, it is
one modulo $p$. Hence $c$ has order dividing $e$ by the
valuation of cyclotomic differences. This proves both exactness
of the scalar quotient and directness.
\end{proof}

\section{The unramified scalar obstruction}\label{sec:ramplus}
We keep $G$, $K$, $K_0$, $V$, $n$ and $e=p^a$ from
Section~\ref{sec:ram}, but drop its two ramification hypotheses.
Write $K^{\mathrm{nr}}$ for the algebraic union of the finite
unramified extensions of $K$, and put
$\Gamma_K=\operatorname{Gal}(K^{\mathrm{nr}}/K)$.
The quotient in the next formula is taken \emph{before} invariants.

\begin{thm}\label{ramplus:main}
For every $K$ such that $[K(\mu_e):K]$ is prime to $p$, there is a
canonical decomposition
\begin{equation}\label{ramplus:formula}
 J_K=\operatorname{im}(J_{K_0}\longrightarrow J_K)
 \ \oplus\
 \left(\frac{\mu_n(K^{\mathrm{nr}})}
 {\mu_e(K^{\mathrm{nr}})}\right)^{\Gamma_K}.
\end{equation}
The second summand is the image of units in $\mathcal O_K[[T]]$
of determinant one over $\mathcal O_K[[T_0]]$.
If $K$ contains $\mu_e$, its elements become scalar after finite
unramified extension. The identification sends such a class to the
scalar modulo $\mu_e$. In this case the projection on this summand
is computed by specializing $L=1$ on any integral lift.
If $K$ does not contain $\mu_e$ under the stated degree hypothesis,
the second summand is zero.
\end{thm}
The hypothesis holds for every finite $K/\mathbf Q_p$ if $V$ has
exponent $p$. In the family of Corollary~\ref{ram:exact} the first
summand is exactly $\bigoplus_i\mathbf Z/(|Q_i|/e)$, by the same
persistence argument. In general its order divides the unramified
bound in c3ed, Theorem~8.1, while the second summand has order
dividing $n/e$.

\subsection{Units with trivial specialization}
Assume first that $\mu_e\subset K$. Denote by $s$ the specialization
$L=1$ with the target $\mathcal O_K[[T]]$ embedded back into
$\Lambda_K$. The lattice determinant after specialization is
the determinant over $\mathcal O_K[[T_0]]$, as is evident in the
coset basis. In particular it is the product of the $V$-character
twists on the commutative subring $\mathcal O_K[[T]]$, by the
finite character decomposition over the fraction field.

\begin{lem}\label{ramplus:relative}
If $\operatorname{Nrd}(u)=1$ for an integral unit with $s(u)=1$,
its generic class is in the image of $J_{K_0}$.
\end{lem}
\begin{proof}
In the proof of Theorem~\ref{ram:main} choose the initial unramified
lift $u_0$ with $s(u_0)=1$ by dividing any lift by its specialization.
Maintain $s(y)=1$ in the filtration. Here are the only changes to
Lemma~\ref{ram:step}.

A correcting unit $h$ constructed by character twists can be
replaced by $h\,s(h)^{-1}$. Indeed $s$ commutes with character
twists on the relevant subgroup, so $s(h)$ is also generically
trivial. For cocycle ratios and integral commutators its
specialization is already one. On each index being corrected
the prescribed leading measure has zero pushforward to $T$
since $s(y)=1$. Thus this normalization does not change that part of
the correction. It preserves support on the relevant subgroup.

In a unique minimum all strict corrections are available since
$\mu_e\subset K$. At a tie $j\le a$ the character derivative is
available as well. After the top correction $P^{j-1}X$ is supported
at the identity, so it vanishes by its zero pushforward to $T$.
At a tie $j>a$ no root of order $p^j$ is needed. Use
$\tau=\pi^r$ in the leading-term proof of Lemma~\ref{ram:leading}.
The two nonzero coefficients give
$P^{j-1}X=\alpha P^j X$ for some $\alpha\in k^\times$, since all
indices are at most $j-1$. Iterating shows that $P^{j-1}X$ is
supported at the identity. Again it vanishes by zero pushforward,
and the power-fibre correction applies.
Consequently every step with $r<E$ proceeds without a scalar.
At $r=E$ absorb an unramified lift as before, then use the deep
logarithm correction and Lemma~\ref{ram:deep}. The residual unramified
unit has reduced norm one because no scalar was retained.
\end{proof}

\subsection{The commutative determinant}
Write $R_K=\mathcal O_K[[T]]$, and let $Q_0$ denote projection onto
$\mathcal O_K[[T_0]]$ in the monomial coset decomposition.
Put $\Delta=\zeta_e-1$. We will use the following calculation.
The setting is related to e025 Wild, Theorem~4.1, which treats
$\mu_n\subset K$. Here only $\mu_e\subset K$ is assumed.

\begin{lem}\label{ramplus:comm}
Suppose $f\in R_K^\times$ has determinant one over
$\mathcal O_K[[T_0]]$ and $\mu_e\subset K$.
\begin{enumerate}
\item Over some finite unramified extension $F/K$, its class in
$K_1(D_F)$ is the class of a scalar $\xi\in\mu_n(F)$, and
$f\equiv\xi\bmod\Delta R_F$.
\item If $f\equiv1\bmod\Delta R_K$, its class in $K_1(D_K)$ is zero.
\end{enumerate}
\end{lem}
\begin{proof}
Every character twist acts trivially modulo $\pi$. Thus $\bar f^n=1$
in the domain $k[[T]]$ and $\bar f=1$. The ordinary logarithm
converges and $Q_0\log f=0$, by taking the log of the product of all
twists, which gives $nQ_0\log f$.
All the calculations below on $T$ use ordinary group elements
as classes, so $P$ is injective on the whole residue measure space.
For a unit $y$ over a finite unramified extension that is one
modulo $\pi^r$, allow
\[
 Q_0\log y\quad\text{to be a scalar}.
\]
This condition is maintained by dividing by scalar units and
character ratios. In the latter case use characters on subgroups
as in Lemma~\ref{ram:derivative}. They extend to $V$ with values in
$\mu_e$, since characters extend over the algebraic closure and
$V$ has exponent $e$. Each ratio is generically trivial and
congruent to one modulo $\Delta$.

Write $X=(y-1)/\tau\bmod\pi$ with $v_K(\tau)=r$, using the
current residue field. At valuation $d$ defined in
Section~\ref{sec:ram}, the series for $Q_0\log y$ gives
\[
 \begin{cases}
 P^m X_{\le m}\text{ supported at }1,& I=\{m\},\\
 P^{j-1}X_{\le j-1}-\alpha P^j X_{\le j}\text{ supported at }1,
     & I=\{j-1,j\}
 \end{cases}
\]
for some nonzero residue scalar $\alpha$ in the second case.
This uses only the expansion at the start of the proof of
Lemma~\ref{ram:leading}, with no bound on $r$.
For a unique minimum, remove all components of index $>m$
by the strict ratios in Lemma~\ref{ram:step}. The remaining
$X$ is supported at $1$ by injectivity of powering on $T$.
Divide by a scalar $1+\tau c$ lifting this leading term.

At a tie first remove all components of index $>j$ in the same
way. If $j\le a$, take $\tau=\zeta_{p^j}-1$.
Pass if necessary to a further unramified extension of degree $p$.
Every element of the preceding residue field now has absolute
trace zero. Apply Lemma~\ref{ram:derivative} on the abelian group
$T$ to remove the index $j$ part. That proof uses only the
unramified integral logarithm on $T_W$ and character twists.
Their generic triviality here follows inside $D_F$ from the
faithful action on $L$. If $j>a$ there is no such part.
In both cases $P^{j-1}X-\alpha P^jX$ is now supported at the
identity. Iterating this equality modulo masses at $1$ shows
that $P^{j-1}X$ itself is supported at $1$, by uniform shrinking
of powers. Injectivity gives the same for $X$. Divide by a
scalar lifting it, again raising the precision by one.

Apply these finite steps for $r=1,\ldots,E$.
For the remaining $y\in1+\pi^{E+1}R_F$ divide by the scalar
$\exp(Q_0\log y)$, and apply Lemma~\ref{ram:deep} to the quotient
inside $D_F$. For a $T$-unit the index-zero class logarithm is
the pushforward of $Q_0\log$ into the classes of $G$. This last
quotient is one modulo $\Delta$. Collecting the scalar factors
therefore gives $f\equiv\xi\bmod\Delta R_F$ with $[f]=[\xi]$
in $K_1(D_F)$. Its reduced norm shows $\xi^n=1$.
Only finitely many unramified extensions were used.

For the second claim start instead at $r=E/\varphi(e)$ with
$Q_0\log y=0$ and keep that equality. A unique minimum requires
no scalar. Every tie has $j\le a$. With $\tau=\zeta_{p^j}-1$
the leading equation is precisely \eqref{ram:tie} by direct
expansion. Hence the trace-zero hypothesis for the character
derivative already holds over $K$. After using it, $P^{j-1}X$
is a mass at the identity over $\mathbf F_p$ and so is $X$.
Remove it by a power of $\zeta_{p^j}$, generically trivial since
$j\le a$. This includes $p=2$, $j=1$ at $r=E$.
The deep remainder is generically trivial over $K$ by
Lemma~\ref{ram:deep}, as required.
\end{proof}

\subsection{Realizing invariant classes}
\begin{lem}\label{ramplus:realize}
Suppose $\mu_e\subset K$. Every element of
$(\mu_n(K^{\mathrm{nr}})/\mu_e)^{\Gamma_K}$ is realized in
Lemma~\ref{ramplus:comm} by a determinant-one unit over $K$.
\end{lem}
\begin{proof}
Represent it by $\xi\in\mu_n(F)$ for a finite unramified extension
$F/K$ of degree $m$. Let $\sigma$ generate its Galois group.
Then $\eta=\sigma(\xi)/\xi\in\mu_e$ is fixed by $\sigma$ and
$\eta^m=1$. Choose a character $\chi$ of $V$ onto $\mu_e$ and
$t\in T$ with $\chi(t)=\eta^{-1}$. In multiplicative notation
$t^m\in T_\chi=\ker(\chi:T\to\mu_e)$.
There exists an augmentation-one unit
$u\in\mathcal O_F[[T_\chi]]^\times$ of coefficient norm
$t^{-m}$. Indeed modulo the next power of the augmentation
ideal the change of the norm from a correction in its $r$-th
power, $r\ge1$, is the coefficient trace on homogeneous forms
of degree $r$ in power series coordinates. This trace is onto
by unramifiedness, via residue trace and successive lifting.
Starting with $1$ and taking the augmentation-adic limit gives
the required unit.

Put $v=tu$, so $\prod_{i=0}^{m-1}\sigma^i(v)=1$.
Choose $\beta\in\mathcal O_F$ of trace one. Then
\[
 h=\sum_{i=0}^{m-1}
 \left(\prod_{l=0}^{i-1}\sigma^l(v)\right)^{-1}\sigma^i(\beta)
 \quad\text{satisfies}\quad \sigma(h)=vh .
\]
It has augmentation one, hence is a unit. With $\theta_\chi$ the
character twist, $\theta_\chi(v)/v=\eta^{-1}$. It follows that
\[
 f=\xi\,\theta_\chi(h)/h
\]
is fixed by $\sigma$, hence belongs to $R_K^\times$.
Its determinant is $\xi^n=1$ by telescoping over characters,
and the ratio is generically trivial over $F$. Thus the
required scalar class occurs.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{ramplus:main}]
Suppose $\mu_e\subset K$. For any integral unit $u$ of reduced
norm one, the unit $f=s(u)$ has determinant one and $u/f$
satisfies Lemma~\ref{ramplus:relative}. This proves generation by
the unramified image and the $T$-units in question.
By Lemma~\ref{ramplus:comm}, $f$ becomes a scalar $\xi$ over
a finite unramified extension. The scalar modulo $\mu_e$ is
unique even modulo the image of $J_{K_0}$ by the untwisted
initial-coefficient argument at the end of the proof of
Theorem~\ref{ram:main}. Thus it is $\Gamma_K$-invariant and
gives a homomorphism on generic classes of the $T$-units.
If this invariant is trivial then $f\equiv1\bmod\Delta R_F$,
which contracts to the same congruence over $K$.
Lemma~\ref{ramplus:comm} proves triviality already over $K$.
This also proves that the two summands intersect trivially.
Lemma~\ref{ramplus:realize} gives surjectivity.

Otherwise $K$ cannot contain $\mu_p$, since adjoining the
remaining $p$-power roots would then have $p$-power degree.
The invariant group in \eqref{ramplus:formula} vanishes.
Indeed either $K^{\mathrm{nr}}$ does not contain $\mu_p$ or
some element of $\Gamma_K$ acts by a power different from
one modulo $p$, hence has no nonzero fixed class on the quotient.
Apply the result over $K'=K(\mu_e)$. For a determinant-one
$T$-unit over $K$ its generic class over $K'$ is identified with
a scalar modulo $\mu_e$ in a finite unramified extension of $K'$.
Choose an automorphism of an algebraic closure over $K$ acting
nontrivially on $\mu_p$. It preserves $K'$ and its maximal
unramified extension, and fixes the original unit. Uniqueness of
the scalar class therefore forces it to be zero.
Consequently extension sends $J_K$ into the unramified image over
$K'$. Transfer back as in Theorem~\ref{ram:main} finishes the proof.
\end{proof}

\begin{cor}[A scalar obstruction without a scalar representative]
\label{ramplus:example}
Take $p=2$, $V=C_2^2$, $T=\mathbf Z_2^2$ with its reduction map,
$L=\mathbf Z_2[V]$, and $K=\mathbf Q_2(\sqrt{-5})$.
Then $J_K\simeq C_2$ while $J_{\mathbf Q_2}=0$ and
$\mu_4(K)/\mu_2(K)=0$. Its nontrivial class becomes $[i]$
over the unramified quadratic extension of $K$.
\end{cor}
\begin{proof}
The field $\mathbf Q_2(\sqrt5)$ is unramified quadratic by the
polynomial $x^2-x-1$ of $(1+\sqrt5)/2$, irreducible modulo two.
The polynomial of $1+i$ is Eisenstein at two. The third quadratic
subfield $K$ of their compositum is ramified, since the unramified
quadratic subfield is unique. Thus $K$ does not contain $i$, but
$K(i)=K(\sqrt5)$ is unramified quadratic over $K$.
Now $n=4$ and $e=2$, and the sole nonidentity coset of
$\mu_4/\mu_2$ is invariant. The unramified group vanishes by c3ed,
Theorem~1.1 with the permutation lattice alone.
Theorem~\ref{ramplus:main} and Lemma~\ref{ramplus:realize}
give the result.
\end{proof}

\paragraph{Detection without logarithmic exhaustion.}
We recall the elementary part of c3ed, Lemma 2.1, so the nonvanishing
claim below can be checked without assuming a calculation of any
integral kernel. Suppose $\mu_e\subset K$. Put
$F=\operatorname{Frac}\mathcal O_K[[T_0]]$ and
$F'=\operatorname{Frac}\mathcal O_K[[T]]$. The lifts $t_v\in T$ form
a basis of $F'$ over $F$ by the free coset decomposition and localization.
Using formal logarithms on $L$ over $F$ linearizes the finite action in
power series coordinates. The substitution is injective by its invertible
linear term and comparison of coefficients. Choose diagonal coordinates
$z_i$ by the character projectors of the finite abelian group.
On lattice fractions take the least lexicographic exponent and leading
coefficient, extended by quotients. On the crossed product
$\sum_v a_v t_v$ collect the coefficients at the least exponent among
the $a_v$ into a single element of $F'$, nonzero by the basis property.
Initial terms multiply by
\[
 (z^\alpha c)(z^\beta d)=z^{\alpha+\beta}\theta_\beta(c)d,
 \qquad \theta_\beta(t_v)=\frac{v(z^\beta)}{z^\beta}t_v .
\]
This proves absence of zero divisors. The algebra is finite over the
fixed field, hence a division ring. It is the classical quotient since
lattice denominators divide products of translates and every nonzero
element becomes invertible. The leading coefficient is multiplicative
modulo the group generated by twist ratios in $F'$, so every product
of commutators has coefficient one modulo such ratios. At the
uniformizer prime all ratios are one modulo $\zeta_e-1$, since
a uniformizer is fixed and twisting is trivial at this precision on
the integral ring. The congruence contracts to the integral ring
by uniformizer divisibility. Thus for a unit $f$ of the $T$-ring,
\[
 [f]=1\text{ in }K_1(D_K)\quad\Longrightarrow\quad
 f\equiv1\pmod{(\zeta_e-1)R_K}.
\]
Here one uses the division-ring description of $K_1$.
In particular if $\xi$ has $p$-power order and its class is trivial,
its order divides $e$, by the valuation of $\xi-1$.

\subsection{An explicit unit for the dyadic example}
In Corollary~\ref{ramplus:example}, choose a first acting basis element
$t$ and write $Z=t^2-1$. There is a representative with just one
square root.
\[
 f=2t+\sqrt{3}\,(1+4Z/3)^{1/2}
 \quad\text{in }\mathcal O_K[[T]]^\times .
\]
Indeed $-15\equiv1\bmod8$ has a square root in $\mathbf Q_2$ by
successive lifting, so $\sqrt3=\sqrt{-15}/\sqrt{-5}$ can be chosen in
$K$. For $r>0$ the coefficient
$\binom{1/2}{r}(4/3)^r$ has $2$-valuation $r-v_2(r!)\ge1$,
ensuring integrality and reduction to the constant term modulo $2$.
The product of $f$ and its twist by $t\mapsto-t$ is $-1$.
Over the four characters the product is one. Since
$(\sqrt3-1)(\sqrt3+1)=2$, each factor has valuation $1/2$
(they differ by $2$). Thus $f\not\equiv1\bmod 2$.
For an integral $T$-unit the initial-coefficient test of c3ed,
Lemma 2.1, before specializing $T$, gives this congruence as a
necessary condition for generic triviality. Hence $[f]\ne1$.
The sign twist is inner in $D_K$, so $[f]^2=[-1]=1$ by the involution
argument. This proves exact order without the upper bound.
The element is visible to the trivial Artin character, whose value
is $2+\sqrt3$. It is a counterexample to accounting for all new
classes by scalar roots already in $K$.

\section{New classes after completion, of unbounded order}\label{sec:gain}
Here is an application where even the entire reduced Whitehead group
before completion fails to supply a single nonidentity class. Finite
acting support has the following precise meaning. Put
\[
 R=\mathcal O_K[[L]],\qquad E_L=\operatorname{Frac}R,
 \qquad D_{\mathrm{rat},K}=\langle E_L,T\rangle_{\rm div}\subset D_K .
\]
The right side is the division subring generated by these elements. All
elements of the abstract group $T$ are allowed, with finite sums before
taking fractions. One could equally use the free abelian group generated
by a $\mathbf Z_p$-basis of $T$ in the computation below.

\begin{thm}[Permutation lattices]\label{gain}
Let $L$ be any faithful permutation lattice, $V$ noncyclic, and
$\mu_e\subset K$. Under the identifications below, the map induced by
inclusion is the natural injection
\[
 \begin{array}{ccc}
 \mathrm{SK}_1(D_{\mathrm{rat},K}) &\longrightarrow& J_K(G)\\
 \big\Vert &&\big\Vert\\
 \mu_n(K)/\mu_e &\longrightarrow&
 \big(\mu_n(K^{\mathrm{nr}})/\mu_e\big)^{\Gamma_K}.
 \end{array}
\]
The right column uses Theorem~\ref{ramplus:main} and c3ed, Theorem 1.1.
The left column and the construction and detection of the new classes
do not need the logarithmic exhaustion in c3ed.
\end{thm}
\begin{proof}
For clarity we verify the graded calculation. The finite sums
$\bigoplus_{t\in T} E_L t$ embed by clearing lattice denominators and
separating their $T$ support in a finite quotient of $T$. The group is
ordered as an abstract torsion-free abelian group, by embedding it in its
rational vector space with an ordered basis. Leading terms multiply and
the ring is a graded division ring of dimension $n^2$ over the graded
centre $E_L^V[T_0]$. Its central localization is $D_{\mathrm{rat},K}$,
by finite dimensionality and absence of zero divisors. Its degree-zero
field has degree $n$ over the degree-zero centre, and the support index
is $n$. It is semiramified in the graded sense. The exterior-square
map of Hazrat--Wadsworth, \href{https://arxiv.org/abs/0812.3433}{0812.3433v1},
Corollary 3.6(iii), is zero by the commuting degree lifts. Their
Theorem 5.7 then gives
\[
 \mathrm{SK}_1(D_{\mathrm{rat},K})=\widehat H^{-1}(V,E_L^\times)
\]
via inclusion. Equivalently the graded ring has the two maximal graded
subfields $E_L[T_0]$ and $E_L^V[T]$ required in their Corollary 3.6(iv).
Here $\widehat H^{-1}$ means the norm kernel on coinvariants.

The regular local ring $R$ is factorial
(\href{https://stacks.math.columbia.edu/tag/0AG0}{Stacks, 0AG0}).
The divisor group on its height-one primes is permutation, so every
norm-one fraction is represented by a norm-one unit in coinvariants. On each orbit the divisor has coefficient sum zero and is a sum of
differences, lifted using prime generators. On passing from units to
fractions the kernel is generated by units $v(g)/g$ for primes $(g)$
fixed by $v$. Indeed, a relation with unit product yields a balanced
flow of divisors on each orbit. Connect the endpoints of each oriented
edge to a common base vertex with fixed paths. The extra paths cancel
by balance, and the product along a loop reduces modulo unit differences
to the ratio for its stabilizer element. These generators have cyclic
norm one, so their augmentations have order dividing $e$.

Split units by augmentation. In permutation coordinates $X_i=x_i-1$
of the lattice, the action permutes the variables. A norm-one unit
of augmentation one is a product of differences $v(h)/h$ with $h$
an augmentation-one unit. In fact its first nonzero homogeneous term
has additive norm zero in the permutation module on monomials of that
degree. On each orbit its coefficients sum to zero since the additive
coefficients are torsion-free. Write the term as a sum of differences
and remove it with the corresponding unit ratios. Iteration gives
a finite product by grouping the convergent products for each $v$
in the commutative ring. Thus only scalars in $\mu_n(K)$ remain.
Those in $\mu_e$ die by cyclic Hilbert 90 using a cyclic subgroup
of order $e$ acting faithfully. The preceding augmentation test proves
there are no further relations. This proves the left column.

On the right, the unramified term is zero by c3ed, Theorem 1.1.
The identification by specialization in Theorem~\ref{ramplus:main}
takes every scalar to its own coset. This proves the assertion.
\end{proof}

\paragraph{Exact cokernel.}
Still assuming $\mu_e\subset K$, put $p^r=|\mu_n(K^{\rm nr})|$ and
$p^s=|\mu_n(K)|$, so $a\le s\le r$.
On the cyclic group of order $p^r$ arithmetic Frobenius acts by some
exponent $u$ with $\gcd(p^r,u-1)=p^s$, since its fixed points are
the roots in $K$. On the quotient by $\mu_e$ the number of fixed
points is therefore $p^{\min(r-a,s)}$. In Theorem~\ref{gain} this gives
\[
 |J_K|=p^{\min(r-a,s)},\qquad
 \operatorname{coker}\big(\mathrm{SK}_1(D_{\rm rat,K})\to J_K\big)
 \simeq \mathbf Z/p^{\min(a,r-s)}.
\]
Thus surjectivity is equivalent to $r=s$. For arbitrary faithful lattices
the same formula computes the quotient of the second summand of
Theorem~\ref{ramplus:main} by the scalar classes defined over $K$.

\begin{cor}[Arbitrary growth at a fixed prime]\label{biggain}
For every prime $p$ and every $a\ge1$, put $m=p^a$, $V=C_m^2$,
$T=\mathbf Z_p^2$ with coordinate reduction and $L=\mathbf Z_p[V]$.
There exists a finite extension $K/\mathbf Q_p$ containing $\mu_m$
such that
\[
 \mathrm{SK}_1(D_{\mathrm{rat},K})=1,\qquad
 J_K(G)\simeq \mathbf Z/m .
\]
The new generator has order $m$ after every finite extension of
coefficients, including extensions over which it is a scalar.
\end{cor}
\begin{proof}
Put $k=\mathbf Q_p(\mu_m)$ and $P=k(\mu_{m^2})$. The cyclotomic
extension $P/k$ is totally ramified of degree $m$ by Eisenstein for
the shifted cyclotomic polynomials. Its group consists of exponents
$1+mj\bmod m^2$ and is cyclic, including $p=2,a=1$.
Take the unramified extension $U/k$ of degree $m$, obtained by lifting a
generator of the degree-$m$ residue extension. Its group is generated
by residue Frobenius. Total ramification gives
$\operatorname{Gal}(PU/k)=C_m\times C_m$. Let $K$ be the fixed field
of the graph of an isomorphism of these two groups. Then $K\cap P=k$,
$KU=KP=PU$, and $PU/K$ is unramified of degree $m$, since its group
acts faithfully on the residue extension. Thus $\mu_{m^2}(K)=\mu_m$
and $K^{\rm nr}$ contains $\mu_{m^2}$. Every exponent $1+mj$ acts
trivially on $\mu_{m^2}/\mu_m$. Theorem~\ref{gain} proves the formulas.

More directly, choose a primitive $m^2$-th root $\xi$. The unit of
Lemma~\ref{ramplus:realize} has determinant one and becomes $[\xi]$
over $PU$. The initial-coefficient test used in
Theorem~\ref{ram:main} forces a trivial power of $[\xi]$ to have
exponent divisible by $m$ over any larger coefficient field.
Its $m$-th power is already trivial over $K$ by the theorem.
Taking a common overfield proves persistence also for extensions
not containing $PU$.
\end{proof}

\paragraph{A finite-support obstruction.}
In particular no representative of the new generator can be obtained
from a matrix invertible over $D_{\mathrm{rat},K}$. Indeed reduced norms
are compatible since the centres embed and scalar extension recovers
$D_K$ (both central simple algebras have degree $n$ and scalar extension
maps nontrivially). This obstruction applies even to rational expressions
in arbitrary group elements of $T$ with lattice-fraction coefficients.

\begin{cor}[A commutative form of the obstruction]\label{commtate}
If $\mu_e\subset K$ and $P_0=\operatorname{Hom}(V,\mu_e)$ acts by
twists on $R_K=\mathcal O_K[[T]]$, then
\[
 \widehat H^{-1}(P_0,R_K^\times)
 \ \xrightarrow{\ \sim\ }\
 \widehat H^{-1}(P_0,(\operatorname{Frac}R_K)^\times)
 \ \simeq\ (\mu_n(K^{\mathrm{nr}})/\mu_e)^{\Gamma_K}.
\]
\end{cor}
\begin{proof}
The unit computation is Lemmas~\ref{ramplus:comm} and
\ref{ramplus:realize}, with the following detail about triviality.
For a norm-one unit congruent to one modulo $\zeta_e-1$, all the
corrections in the second part of Lemma~\ref{ramplus:comm} are twist
ratios, since the scalar $\zeta_{p^j}$ is itself a ratio on a monomial.
Continue the strict corrections through depth $2E$.
At depth $2E+1$ write the logarithm as a sum of terms $Y_v$ over
$v\ne0$, using $Q_0\log=0$. Choose $\chi(v)\ne1$ and use
$\exp(Y_v/(\chi(v)-1))$ as input to the twist ratio. It converges
since the denominator has valuation at most $E/(p-1)$. Thus the
class is zero already on unit coinvariants. The scalar after unramified
extension is determined modulo $\mu_e$ by the congruence, as all
twist ratios are one at that precision. The divisor argument in
Theorem~\ref{gain} gives surjectivity onto the fraction group.
For injectivity, at the uniformizer prime every fraction is a unit
times a power of the fixed uniformizer. Its twist ratio is still one
modulo $\zeta_e-1$ there. Contraction to the power series ring gives
the same congruence for integral products of these ratios.
\end{proof}

\paragraph{Galois realization.}
For a fixed $p$, all examples of Corollary~\ref{biggain} work over the
same degree-$p$ layer of the cyclotomic $\mathbf Z_p$-extension of
$\mathbf Q(i)$, with only $p$ allowed to ramify at finite places.
Indeed $G$ has the two generators of $T$ and one regular lattice
generator. Apply the free two-generator construction in c3ed,
Theorem 9.1(1), using the first acting generator for the cyclotomic
coordinate. Its wreath-product argument only requires a target with
a map to $\mathbf Z_p$ and at most $1+p$ generators of the indicated
coordinates. This assertion concerns the group of the tower. The
coefficient field $K$ varies with $a$ and plays no role in its Galois
construction. No existence of an arithmetic zeta class is asserted.

\section{Lattice units representing the entire Artin kernel}
\label{sec:latticeunits}
In this section the coefficient ring is $\mathbf Z_p$, including $p=2$.
Let $T$ be a finite rank free abelian pro-$p$ group mapping onto a finite
abelian $p$-group $V$, with kernel $T_0$. Let $L$ be a $V$-lattice and
$G=L\rtimes T$. Write $R=\mathbf Z_p[[L]]$, $I=\ker(\varepsilon:R\to\mathbf Z_p)$,
$U_2=1+I^2$, $\Lambda=\mathbf Z_p[[G]]$. Write $e_x$ for the monomial of $x\in L$.
Use $\mathcal D(G)$ for the kernel on $K_1(\Lambda)$ of all finite-image
Artin determinants. Define
\[
 H=H_1(V,L),\qquad
 H_j=\sum_{\substack{W\le V\\d(W)\le j}}
 \operatorname{im}\big(H_1(W,L)\longrightarrow H_1(V,L)\big)
 \quad (j=1,2),
\]
where $d(W)$ is the least number of generators. Subscripts on $H$ without
arguments here denote these subgroups. All maps from subgroups are induced
by inclusion.

\begin{theorem}[Explicit representatives and the effect of completing the acting group]
\label{thm:latticeunits}
There are canonical isomorphisms and a quotient map
\[
 \widehat H^{-1}(V,U_2)\simeq H/H_1
 \ \longrightarrow\ H/H_2\simeq\mathcal D(G).
\]
The composite is induced by putting an ordinary commutative lattice unit
into $\Lambda$. Explicitly, if $c=\sum_i[v_i]\otimes x_i$ with
$\sum_i(v_i-1)x_i=0$, take the unique $h(c)\in U_2$ satisfying
\begin{equation}\label{eq:latticeunit}
 \mathcal L(h(c))=\sum_i(e_{v_i x_i}-e_{x_i}).
\end{equation}
Here $\mathcal L$ is the integral group logarithm. The class of $h(c)$
in $K_1(\Lambda)$ is zero precisely for $[c]\in H_2$.

Assume now that $L$ is faithful. Inside the classical quotient algebra
$D$ of $\Lambda$, let $D_{\rm rat}$ be the division subring generated by
$E=\operatorname{Frac}R$ and the group elements of $T$. Then $h$ induces
an injection
\[
 H/H_1\lhook\joinrel\longrightarrow \mathrm{SK}_1(D_{\rm rat}).
\]
On this subgroup the map to $K_1(D)$ kills at least $H_2/H_1$.
Its image is exactly the image of $\mathcal D(G)$ in $K_1(D)$.
This does not assert injectivity of the latter localization.
\end{theorem}

\subsection{Two elementary calculations with the logarithm}
We use the integral logarithm of c3ed, Lemma 4.1, on augmentation-one
units. Its assertions on these units hold on each of the groups below
by the same finite $p$-group result and inverse limit. In particular these
assertions require neither a faithful action nor a torsion-free lattice
in the auxiliary central extension. We use c3ed, Theorem 3.1, only for
the order of $\mathcal D(G)$ at the end of the integral argument.

For $R$, the map $x\mapsto e_x-1$ identifies $L$ with $I/I^2$ by power
series coordinates. The first moment $m:I\to L$ is the resulting quotient
map, so $m(e_x-1)=x$. Put $C=\ker m$. The logarithm gives a $V$-equivariant
isomorphism
\[
 \mathcal L:U_2\xrightarrow{\ \sim\ } C .
\]
Indeed, on $1+I$ the image is $C$ and the kernel consists of monomials,
since finite characters separate the abelian group rings. The scalar
augmentation is one. The derivative $u\mapsto u-1\bmod I^2$ splits off
the monomials, proving the assertion. These maps are continuous and
the groups compact.

For a finite group $S$ acting here put
$\widehat H^{-1}(S,X)=\ker(N_S:X_S\to X^S)$ with the product norm for
multiplicative groups. We claim for every $S\le V$ that
\begin{align}
 \widehat H^{-1}(S,I)&=0,\label{eq:augvanish}\\
 \operatorname{im}\big(H_1(S,I)\to H_1(S,L)\big)
 &=\sum_{s\in S}\{[s]\otimes x:x\in L^s\}.
 \label{eq:cyclicimage}
\end{align}
At finite level the augmentation module of $\mathbf Z_p[L/p^nL]$ is a
permutation module on the nonzero $x$, with basis $e_x-1$.
For each orbit the norm on coinvariants sends its generator to the
stabilizer order times the orbit sum, hence is injective. A degree-one
cycle on the orbit is a balanced sum of directed edges $x\to s x$.
Choose paths from a fixed vertex to all others and subtract along each edge
the difference of the two chosen paths. Balance cancels the added paths
in the sum. Each resulting loop is a stabilizer symbol by the bar relation
\[
 [s+t]\otimes x=[s]\otimes t x+[t]\otimes x
 \quad\text{modulo boundaries}.
\]
Here and below the differential on one-chains is $(s-1)x$.
For \eqref{eq:augvanish} the equations expressing a norm-zero element
as $\sum_s(s-1)b_s$ can be solved at every level. The corresponding
closed sets of lifts in $I^{|S|}$ are nested and nonempty, giving a
solution in $I$. For \eqref{eq:cyclicimage} reduce the moment modulo
$p^n$, collect stabilizer terms with the same $s$ into a single $x_{s,n}$,
and allow a boundary of a two-chain. Lifts in
$L^{|S|}\times C_2(S,L)$ solving the moment equation and all fixed-point
equations modulo $p^n$ again form nested nonempty compact sets.
Conversely lift $[s]\otimes x$ by $[s]\otimes(e_x-1)$.
For a cyclic group generated by $s$ the bar relation reduces every cycle
to such a symbol.

The exact sequence $0\to C\to I\to L\to0$ now identifies
$H/H_1$ with $\widehat H^{-1}(V,C)$ by the connecting map. Explicitly,
lift a cycle to a one-chain in $I$ and take its differential in $C$.
Its norm is zero. An element of $C$ of norm zero is such a differential
by \eqref{eq:augvanish}, and the kernel is \eqref{eq:cyclicimage} by
subtracting a one-chain in $C$ whenever the differential is a coinvariant
relation. This proves \eqref{eq:latticeunit} and also
\begin{equation}\label{eq:cycUtwo}
 \widehat H^{-1}(S,U_2)=0\qquad(S\text{ cyclic}).
\end{equation}

In $\Lambda$ the two terms in each summand of \eqref{eq:latticeunit}
are conjugate. Thus the integral class logarithm is zero. Its kernel
description leaves only a group element modulo $\mathcal D(G)$, since
the augmentation is one. Reduction to the commutative ring of $G^{\rm ab}$
kills $\mathcal D(G)$ by separation with finite characters. The element
$h(c)$ has zero derivative there, whereas a monomial has derivative the
corresponding element of $G^{\rm ab}$. For this last assertion even in
the presence of torsion, the continuous first moment on the abelian
group ring sends products of two augmentation elements to zero and
sends $e_x-1$ to $x$. Consequently $h(c)$ represents an element of
$\mathcal D(G)$. The map factors through coinvariants because $V$ acts
by conjugation in $\Lambda$.

\subsection{Detecting the relations by a central extension}
Choose a surjection $P\to L$ from a finite free $\mathbf Z_p[V]$-module
and let $B$ be its kernel. Write $I_V B=\sum_v(v-1)B$.
The connecting map
\[
 \delta:H\hookrightarrow B/I_V B,\qquad
 [c]\longmapsto r\bmod I_V B,\qquad
 r=\sum_i(v_i-1)\widetilde x_i
\]
uses arbitrary lifts $\widetilde x_i\in P$. Injectivity follows from
$H_1(V,P)=0$, also given by the free-orbit argument above.
Put
\[
 P'= (P/I_V B)/\delta(H_2),\qquad
 Z=(B/I_V B)/\delta(H_2),\qquad
 \widetilde G=P'\rtimes T .
\]
These are compact groups, with $Z$ central in $\widetilde G$ and
$\widetilde G/Z=G$. The groups $H$ and $H_j$ are finite since the
bar chains have finite rank and rational averaging kills positive homology.
Every commuting pair in $G$ has commuting lifts. Indeed the condition
for $(x,t),(y,s)$ to commute is
$(\bar t-1)y-(\bar s-1)x=0$. The error upstairs is the image of
$\delta$ on this two-term cycle from $\langle\bar t,\bar s\rangle$.
Thus multiplication by $Z$ acts freely on the conjugacy classes of
$\widetilde G$, and its orbits are exactly the fibres over those of $G$.

Write $\mathcal{C}(F)$ for the profinite space of conjugacy classes of a
profinite group $F$ and $\langle g\rangle$ for a point mass. On
\[
 M_{\rm rel}=\ker\big(\mathbf Z_p[[\mathcal{C}(\widetilde G)]]
 \to \mathbf Z_p[[\mathcal{C}(G)]]\big)
\]
there is a continuous linear function $d_Z:M_{\rm rel}\to Z$ satisfying
\[
 d_Z(\langle zg\rangle-\langle g\rangle)=z
 \quad(z\in Z),
\]
writing the target additively. To construct it modulo an open subgroup
$Z'\le Z$, take a clopen transversal for the free finite $Z/Z'$-action
on $\mathcal{C}(\widetilde G)/Z'$. Such a transversal exists by taking
small clopen neighborhoods disjoint from their nonidentity translates
and refining the resulting finite cover of the orbit space to a disjoint
partition. Integrate the resulting coordinate in $Z/Z'$ against the
measure. Changing the transversal adds a function from the base, whose
integral is zero. This proves compatibility and gives the limit.

Let $J=\ker(\mathbf Z_p[[\widetilde G]]\to\Lambda)$. Then
\begin{equation}\label{eq:relativezero}
 d_Z\mathcal L(w)=0\qquad(w\in 1+J).
\end{equation}
Indeed $J$ is the closed ideal generated by $z-1$ for $z\in Z$,
as can be checked on finite quotients. In the profinite topology
$1+J$ is generated by
\[
 1+\lambda (z_1-1)\cdots(z_k-1)g,\qquad
 k\ge 1,\quad\lambda\in\mathbf Z_p,\quad g\in\widetilde G .
\]
To see this, work in each finite coefficient and group quotient, where
the image of $J$ is nilpotent by augmentation nilpotence modulo $p$.
Successive powers are additively generated modulo the next power by the
displayed increments, by centrality. Each displayed unit belongs to the
abelian closed subgroup ring for $F=\overline{\langle Z,g\rangle}$.
Its logarithm there projects to zero on $F/Z$. On that relative module,
$d_Z$ after class projection equals the ordinary first moment in $F$
viewed in $Z$, since they agree on $\langle zf\rangle-\langle f\rangle$,
which span densely by finite approximation. The first moment vanishes
by the integral logarithm theorem. Continuity gives \eqref{eq:relativezero}.

Use the commutative logarithm on $P$ to choose $\widetilde h$ of
augmentation one and zero derivative with
\[
 \mathcal L(\widetilde h)=
 \sum_i(e_{v_i\widetilde x_i}-e_{\widetilde x_i})-(e_r-1).
\]
The right side has zero first moment. It follows by uniqueness that
$\widetilde h$ maps to $h(c)$. Its logarithm in the class module of
$\widetilde G$ is $-(\langle r\rangle-\langle 1\rangle)$, with $r$
now denoting its image in $Z$. If $h(c)$ vanishes in $K_1(\Lambda)$,
the class of $\widetilde h$ upstairs is represented by a product of
units in $1+J$. In fact, stabilize and lift the elementary factors of
its reduction, leaving a matrix congruent to the identity modulo $J$.
Elimination uses pivots in $1+J$ since $J$ is in the Jacobson radical,
and the diagonal entries remain in $1+J$. Equation \eqref{eq:relativezero}
therefore forces $r=0$ in $Z$. Injectivity of $\delta$ shows that
$[c]\in H_2$.

Finally $|\mathcal D(G)|=|H/H_2|$. Indeed, by c3ed, Theorem 3.1,
its dual is the kernel of restriction to the bicyclic subgroups in
$H^2(V,L^*)$ for $L^*=\operatorname{Hom}(L,\mathbf Z_p)$. Rational
averaging identifies the latter cohomology naturally with
$H^1(V,\operatorname{Hom}(L,\mathbf Q_p/\mathbf Z_p))$, which is dual
to $H$ by dualizing bar chains into a divisible group. Restriction
is dual to inclusion on homology. Since the kernel of our map from
$H$ is contained in $H_2$, the order equality proves both surjectivity
and the asserted precise kernel.

\subsection{What survives before completing the acting variables}
The map
$\widehat H^{-1}(V,U_2)\to E^\times_V$
is injective. Here are details accounting for possible divisors.
The regular local power series ring $R$ is factorial, so
\[
 1\longrightarrow R^\times\longrightarrow E^\times
 \longrightarrow \operatorname{Div}(R)\longrightarrow 0
\]
is exact with a permutation group on the height-one primes at the right.
The kernel on unit coinvariants comes from $H_1(V,\operatorname{Div}(R))$.
By the orbit argument it is generated by classes $v(f)/f$ for a generator
$f$ of a prime fixed by $v$. These are units of norm one for
$\langle v\rangle$. The decomposition
$R^\times=\mathbf Z_p^\times\times L\times U_2$ is $V$-equivariant.
Each such unit therefore has trivial $U_2$ component in coinvariants
by \eqref{eq:cycUtwo}. This proves injectivity.

Regard $T$ as an abstract group and form the ring of finite sums
$\sum_t a_t t$, $a_t\in E$, with the given action. It embeds in $D$.
Clear lattice denominators on the left and project $T$ modulo a sufficiently
small open subgroup of $T_0$ separating the finite support, leaving $L$
unchanged. This proves linear independence. Choose a translation-invariant
total order on $T$, for instance by ordering a rational basis after
tensoring the torsion-free group with $\mathbf Q$ and using lexicographic
order on finite supports. Lowest terms multiply by
$(a t)(b s)=a\bar t(b)(t+s)$, so the ring is a domain.
Localize at the nonzero elements of the central group algebra
$E^V[T_0]$ of finite sums. The result has dimension $|V|^2$ over
$\operatorname{Frac}(E^V[T_0])$, by the fixed-field theorem and coset
decomposition. It is thus the division ring $D_{\rm rat}$. Commutation
with $E$ forces support in $T_0$ by faithfulness, and commutation with
$T$ gives exactly the indicated centre after clearing central denominators.
The lowest coefficient taken in $E^\times_V$ is a homomorphism on
nonzero sums and extends by quotients. It gives a retraction
$K_1(D_{\rm rat})\to E^\times_V$ by the description of $K_1$ of a
division ring. Over the centre the field $\operatorname{Frac}(E[T_0])$
is a maximal subfield and the reduced norm on $E$ is $N_V$, by
the same coset calculation. This proves the rational assertion.
The maps into $D$ from $D_{\rm rat}$ and from $\Lambda$ agree on the
representing units, which proves the image statement. No extension
of the lowest coefficient to completed sums has been used.

\begin{corollary}[A strict loss of classes]\label{cor:syzygyloss}
Suppose $V$ has cyclic factors of orders $d_1\ge d_2\ge\cdots$ with
at least two factors. For generators $v_1,\ldots,v_m$ from these factors
let $L$ be the dual of the kernel of
$\mathbf Z_p[V]^m\to I_V$, sending the $i$th basis element to $v_i-1$,
where $I_V$ is the augmentation ideal. Then
\[
 H/H_1\simeq\mathbf Z/(|V|/d_1),\qquad
 H/H_2\simeq\mathbf Z/(|V|/(d_1d_2)).
\]
In particular the map on reduced Whitehead groups from $D_{\rm rat}$
to $D$ has a cyclic subgroup of order $d_2$ in its kernel.
\end{corollary}
\begin{proof}
Dualizing gives $0\to\mathbf Z_p[V]/\mathbf Z_p N_V\to
\mathbf Z_p[V]^m\to L\to0$, where $N_V=\sum_{v\in V}v$.
Rationally $L$ contains a regular summand, giving faithfulness.
For $W\le V$ the connecting map identifies $H_1(W,L)$ with the
torsion of $(\mathbf Z_p[V]/\mathbf Z_p N_V)_W$.
Indeed the adjacent free module has zero first homology and torsion-free
coinvariants, and rational averaging gives injectivity on the left
of the rational coinvariant sequence. In the orbit basis this torsion
is generated by the sum of the cosets, of order $|W|$. Passage to
$V$ multiplies that generator by $[V:W]$. The largest orders among
cyclic and bicyclic subgroups are $d_1$ and $d_1d_2$, respectively.
For the second bound the exponent is at most $d_1$ and the subgroup
of $d_2$-multiples is cyclic. The assertions follow.
\end{proof}
For $V=C_2^3$ this gives a class of order four before completion
and order two in integral $K_1$ via the same unit. Its order after the
combined operations of completion and localization is one or two.
For $V=C_2^2$ the corresponding orders are two, one, one.

\section{The full reduced Whitehead group with finite acting support}
\label{sec:ratfull}
Continue the notation of Section~\ref{sec:latticeunits} with $L$ faithful.
Put $A_W=\operatorname{tors}(L_W)$ for $W\le V$ and use the natural
maps on coinvariants to define
\[
 A_{\rm cyc}=\sum_{\substack{S\le V\\ S\ {\rm cyclic}}}
 \operatorname{im}(A_S\to A_V).
\]
\begin{theorem}\label{thm:ratfull}
Inclusion of the coefficient field and the two representatives
$x\mapsto e_x$, $c\mapsto h(c)$ induce isomorphisms
\[
 \mathrm{SK}_1(D_{\rm rat})\simeq \widehat H^{-1}(V,E^\times)
 \simeq A_V/A_{\rm cyc}\oplus H/H_1 .
\]
Consequently its entire image in $K_1(D)$ is generated by the lattice
classes of torsion coinvariants together with the localized Artin kernel.
In particular $0\oplus H_2/H_1$ is contained in the kernel of passage
to $D$.
\end{theorem}

\begin{proof}
The first isomorphism is an application of Hazrat and Wadsworth,
\emph{SK$_1$ of graded division algebras}, arXiv:0812.3433v1,
Corollary~3.6(iii)--(iv) and Theorem~5.7. To check the hypotheses, the
finite sums $\bigoplus_{t\in T} Et$ of Section~\ref{sec:latticeunits}
form a graded division ring. Its grading group is torsion-free abelian,
every nonzero homogeneous element is invertible and the dimension over
the graded centre $E^V[T_0]$ is $|V|^2$. The degree-zero field is $E$,
the degree-zero central field is $E^V$, and both the field degree and
the index of the central support are $|V|$. Thus it is semiramified.
The exterior-square map in their (3.7) is zero because all degrees admit
commuting lifts in $T$. Equivalently, $E[T_0]$ and $E^V[T]$ are maximal
graded subfields of degree $|V|$, respectively unramified and totally
ramified. Theorem~5.7 passes to the central fraction algebra
$D_{\rm rat}$ by inclusion, so the isomorphism is induced by
coefficient units. This is precisely the surjectivity supplement to
the lower bound of Section~\ref{sec:latticeunits}.

For the second isomorphism, the divisor group of $R$ is permutation,
so its degree minus one Tate group vanishes by the orbit calculation.
Every norm-one element of $E^\times$ is therefore, up to coinvariant
relations, a unit of $R$. By the divisor argument in
Section~\ref{sec:latticeunits}, the kernel on unit coinvariants is
generated by units with cyclic norm one. Conversely every such unit
dies by cyclic Hilbert 90 in $E$ since the action is faithful.
Split the unit group as $\mathbf Z_p^\times\times L\times U_2$.
A scalar of $|V|$-th power one here is trivial except possibly $-1$
at two for $V\ne 1$, which is killed by any involution. On $L$ the
norm kernel on coinvariants is the torsion by rational averaging,
and its cyclic contributions are precisely $A_{\rm cyc}$.
On $U_2$ apply Theorem~\ref{thm:latticeunits} and
\eqref{eq:cycUtwo}. The two representatives remain separate since
both the splitting and the cyclic norm maps respect the three factors.
The assertions after passage to $D$ follow from
Theorem~\ref{thm:latticeunits}.
\end{proof}

\begin{corollary}[Independent prescription of the kernel and the target]
\label{cor:projection}
For any two finite abelian $p$-groups $B_0,B_1$, including zero,
there is a torsion-free metabelian group $G=L\rtimes\mathbf Z_p^2$
with bicyclic action for which the comparison has the following form up to isomorphism.
\[
 \begin{array}{ccc}
 \mathrm{SK}_1(D_{\rm rat})&\longrightarrow&
 J_{\mathbf Q_p}(G)=\mathrm{SK}_1(D)\cap\operatorname{im}K_1(\Lambda)\\
 \big\Vert &&\big\Vert\\
 B_0\oplus B_1 &\xrightarrow{\quad\operatorname{pr}_2\quad}& B_1.
 \end{array}
\]
Here $\mathcal D(G)=0$. This assertion concerns the displayed target
and makes no claim on additional elements of $\mathrm{SK}_1(D)$ outside
the integral image.
\end{corollary}
\begin{proof}
Write $B_i$ as sums of cyclic factors of orders $p^b$ with $b\ge1$,
and take $a\ge1$ at least every such $b$.
Use $V=C_{p^a}\times C_{p^a}$ and, for each factor, the quotient
$Q_b=C_{p^a}\times C_{p^b}$ by reduction of the second coordinate.
Inflate to $V$ the following lattices, one per factor.
\begin{itemize}
\item for $B_0$, the dual syzygy of Corollary~\ref{cor:syzygyloss}
formed over $Q_b$,
\item for $B_1$, the lattice $J_{Q_b}=\mathbf Z_p[Q_b]/\mathbf Z_p N_{Q_b}$.
\end{itemize}
Take their direct sum with one regular $V$-lattice for faithfulness.
Both summands in Theorem~\ref{thm:ratfull} are additive in $L$ by their
homological descriptions. They are also unchanged by inflating a lattice
from $Q_b$. For the first summand this follows from coinvariants and
lifting each cyclic generator. For the second use
$H/H_1=\widehat H^{-1}(V,U_2)$. The coinvariants are unchanged and
the norm becomes the quotient norm raised to the kernel order.
There is no new kernel since $U_2$ is torsion-free by the logarithm.

A dual syzygy contributes $\mathbf Z/p^b$ to $H/H_1$ by
Corollary~\ref{cor:syzygyloss}. Its coinvariants are free, as seen
by taking coinvariants of the sequence in that proof. The finite
coinvariants of $J_{Q_b}$ map to zero in a free module.
For $Q=Q_b$ the norm lattice $J_Q$ has $H_1(Q,J_Q)=0$ because
$\mathbf Z_p\to\mathbf Z_p[Q]_Q$ in its defining sequence is
multiplication by $|Q|$. Its coinvariants are $\mathbf Z_p/|Q|$.
For each cyclic $S\le Q$ the torsion of $(J_Q)_S$ is generated by
the sum of the cosets, mapping to $[Q:S]$ modulo $|Q|$.
Thus the first summand in Theorem~\ref{thm:ratfull} is $\mathbf Z/p^b$
on this lattice. The regular lattice contributes nothing.
Since $V$ is bicyclic, $H=H_2$ and every $B_0$ class dies in
$K_1(\Lambda)$. On $B_1$ the map to $K_1(D)$ is injective by the
character test of c3ed, Lemma~2.1: sending one identity basis class
to a primitive $|Q_b|$-th root and all other factors to one forces
the corresponding exponent to be divisible by $|Q_b|/p^a=p^b$.

It remains to verify exhaustion for these mixed lattices.
We use the unramified logarithm elimination in c3ed, Lemmas~4.1--4.4
and the proof of Lemma~5.1, with the following check on the extra
summands. For every cyclic $S\le Q$ and dual syzygy $Y$ over $Q$,
the two defining sequences with middle terms free on $S$ give
\[
 H^1(S,Y)\simeq H^2(S,J_Q)\simeq H^3(S,\mathbf Z_p)=0 .
\]
Inflation to cyclic subgroups of $V$ preserves this vanishing since a
cocycle is zero on the finite kernel acting trivially on a lattice.
The regular summand likewise has vanishing cyclic first cohomology.
Hence all cocycles required by the power-fibre argument can be taken
on the norm lattices, extended by zero on the new summands. In the
symbol calculation of c3ed, Lemma~4.4, the same representatives,
bilinearity and local zero relations apply, and the first moment on
them still takes values in the direct summand of norm-lattice
coinvariants. The evaluation argument of c3ed, Lemma~5.1, thus
annihilates every such sum of zero first moment. These are the only
uses of the special lattice family in eliminating the logarithm.

Explicitly, a norm-one integral representative therefore reduces,
modulo units trivial in $K_1(D)$, to a scalar root times a group
element times an Artin-kernel class. The latter is trivial because
$H=H_2$. The norm on the group element forces its $T$ coordinate
to be zero and its $L$ coordinate to have zero $V$-norm, by the
coset matrix. The remaining scalar has $|V|$-th power one, and a
possible $-1$ at two dies by the cyclic calculation above. Only
torsion coinvariants from the $J_{Q_b}$ remain. This proves
surjectivity, including when $B_1$ is zero.
\end{proof}

\section{Scope and dependencies}
We use the private draft c3ed, \emph{Exact wild kernels of equivariant
Iwasawa determinants}, Section 2 for the fraction algebra and leading
coefficient test, Theorem 3.1 for the size of the integral Artin kernel,
and Lemma 4.1 for the integral logarithm over unramified coefficients.
Lemma 4.3 supplies the scalar argument on $T$ in
Lemma~\ref{ram:sign}. Theorems 1.1 and 8.1 of c3ed are used only where
an unramified value or its finiteness is invoked.
Corollary~\ref{cor:projection} checks the hypotheses of the elimination
and pairing argument there in the presence of new summands.
The cyclotomic realization is optional. These are research inputs
pending independent verification.

The computation of the commutative Tate group extends the setting of
e025 Wild, Theorem 4.1, where $\mu_n\subset K$. The graded comparison
uses Hazrat--Wadsworth as indicated above. For both coefficient rings,
regular local factoriality applies to power series rings over a complete
DVR. The division-ring $K_1$ calculation is the Dieudonn\'e determinant
as in \href{https://sites.math.rutgers.edu/~weibel/Kbook/Kbook.III.pdf}{Weibel, III.1.2.4}.
For classical localization the criterion is the pair used in
\href{https://hexagonmath.org/2612.10245v3}{2612.10245v3}, Part II.
Theorem II.1.2 there gives an annihilator, with a separate prime-to-$p$
calculation. Here we compute $p$-primary terms for finite actions on an
infinite lattice. Neither the absolute orientations of
\href{https://github.com/openai/math/blob/main/history.md}{OpenAI, December 31 collection, XV and XV.A}
nor the existence results of Parts I and IV are inputs.

The class on $C_2^3$ in Corollary~\ref{cor:syzygyloss} remains a precise
localization question. The new classes of Section~\ref{sec:gain}
are distinguished by integral Artin tests. The comparison does not
claim that the full reduced Whitehead group of $D_K$ is integral.

AI tools used: ChatGPT
\end{document}